\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newcommand{\word}[1]{\texttt{#1}}

\title{Optimal Consistent Guessing in Bulls and Cows}
\author{Mingon Kim\\[2pt]\small Independent Researcher, Busan, Republic of Korea}
\date{}
\hypersetup{pdftitle={Optimal Consistent Guessing in Bulls and Cows},pdfauthor={Mingon Kim}}
\begin{document}
\maketitle
\begin{abstract}
A simple Bulls and Cows solver always guesses the smallest remaining possible
secret. What should it guess if it wants to finish in the fewest turns on
average? We solve the decision tree under the rule that every guess must still
be a possible secret. With four distinct decimal digits the optimal total is
26,688 guesses over 5,040 secrets when a leading zero is allowed, and 23,620
over 4,536 secrets when it is forbidden. An eleven-secret position shows
why the guess leaving the fewest candidates on average can take longer to
finish. In a 216-secret position, reuse of solved states, symmetry and
lower bounds reduce the number of guess evaluations from 94,765,680 to
34,531 while selecting the same guess. We give exact averages through
length four and bounds through length ten. In a separate four-digit
experiment with no leading zero, allowing probes outside the remaining
candidates yields a playable strategy costing 23,499 guesses.
\end{abstract}

\section{Eleven secrets and two good questions}
A person chooses a string of distinct decimal digits and keeps it hidden. A
computer guesses a string of the same length. The person reports a
\emph{bull} for each correct digit in its correct position, and a
\emph{cow} for each other shared digit. For example, the guess \word{1023}
against the secret \word{1204} gives one bull and two cows. Throughout,
the final correct guess counts as a turn, even when one secret remains.
Each legal secret initially has equal probability. In the main game every
guess must be \emph{consistent}: it has to fit every response received so
far. The rule on leading zero applies to both secrets and guesses.

Consider a four-digit game in which no string may start with zero. Suppose
\word{1023} gives $(0,3)$ and \word{4102} gives $(2,1)$, with bulls listed
first. Eleven secrets remain:
\[
\begin{gathered}
\word{2105},\ \word{2106},\ \word{2107},\ \word{2108},\ \word{2109},\
\word{3104},\\
\word{3142},\ \word{3402},\ \word{4130},\ \word{4301},\ \word{4312}.
\end{gathered}
\]
Which should the computer call next? Two plausible answers come from
asking different questions about the same eleven games.

\begin{center}\small
\begin{tabular}{lccc}
\toprule
Guess & Response group sizes & Mean survivors & Mean turns to finish\\
\midrule
\word{3142} & $5,2,1,1,1,1$ & $33/11$ & $32/11$\\
\word{2105} & $4,4,1,1,1$   & $35/11$ & $30/11$\\
\bottomrule
\end{tabular}
\end{center}
The last column includes the guess on that row and assumes optimal play
afterwards. To read the third column, imagine playing each of the eleven
games once. A group of five contributes five survivors on each of five
occasions. Thus a response group of size $a$ enters the sum as $a^2$.
The winning response has one survivor for this calculation and zero
future turns. Checking all eleven guesses gives three minimizers of the
mean survivor count, \word{3142}, \word{4301}, and \word{4312}.
The five guesses \word{2105} through \word{2109} minimize the number of
turns to finish. No tie-breaking rule can make the two selections agree
here. The identities of the survivors determine how easily later guesses
can tell them apart.

\section{A cost that counts whole games}
Let $S$ be the current set of possible secrets and $S_{q,r}$ the subset
giving response $r$ to guess $q$. If $N=|S|$, the expected number of
survivors after one guess is $\sum_r |S_{q,r}|^2/N$. For the full game
write $L(S)$ for the smallest possible \emph{sum} of all future turns over
the secrets in $S$. With string length $n$, it satisfies
\begin{equation}
 L(\varnothing)=0,\qquad L(\{s\})=1,\qquad
 L(S)=|S|+\min_{q\in S}\sum_{r\ne(n,0)} L(S_{q,r}).
 \label{eq:cost}
\end{equation}
The first term charges every secret one turn for the proposed guess.
The winning game stops there. In each other game $q$ has been eliminated,
so the next set is strictly smaller. Induction on $|S|$ proves the
recurrence, since the continuation in one response group can be chosen
independently of the others. Dividing $L(S)$ by $|S|$ gives the uniform
mean. Optimizing the largest possible number of turns would give a
different objective.

There is a practical distinction between playing a game and computing a
strategy. With a leading zero allowed, guess \word{0123}. A reply of
$(1,2)$ leaves 216 secrets. The computer playing that game can proceed
entirely within those 216. Computing $216^2$ responses supplies the
next partition for every consistent second guess. Equation~\eqref{eq:cost}
also needs the future costs of the resulting parts. To judge an opening
before hearing its reply, all its response groups enter the total. The
full list of first responses and optimal continuations accompanies the paper.

Knuth's classical Mastermind analysis considered a repeated-colour game
and guaranteed a worst-case number of guesses \cite{knuth}.
Kooi compared one-step selection criteria, including the mean survivor
count and response entropy \cite{kooi}. Tanaka computed the optimal
expected cost in four-digit MOO with a leading zero allowed and all legal
strings available for guessing \cite{tanaka}. Work on deductive games
also treats worst-case guarantees \cite{chen,jaeger}; Liu and Chen
evaluated filtering and recommendation strategies for Bulls and Cows
at several lengths \cite{liu}. Here the feasible-guess restriction
enters explicitly as $q\in S$.

\section{Exact search with less repeated work}
The search uses three reductions in addition to storing the score of each
pair of strings. First, once a set of surviving secrets has been solved,
the search stores its optimal cost and a minimizing guess under a key
containing the sorted candidate identifiers. Set size alone would give a
wrong answer. After the opening \word{1023} with no leading zero, both
$(1,2)$ and $(2,0)$ leave 180 candidates, yet the optimal additional
sums are 739 and 685, respectively. Score storage serves a different
purpose. A guess and secret can exchange roles without changing their score.

Second, relabelling the digits simultaneously in a guess and a secret
preserves their score. With a leading zero allowed, one opening therefore
suffices. With a leading zero forbidden, the admissible transformations
fix digit zero and position one. The remaining digit labels and the last
three positions can be permuted. There are then two opening classes for
four digits. An opening containing zero represents 1,512 legal strings
and an opening without zero represents 3,024. We use \word{1023} and
\word{1234} as representatives. Within a first-response group we compare
representatives of second guesses using transformations that also preserve
the opening. At deeper nodes we use the actual survivor sets.

Third, any consistent guess can finish one game immediately. If a node
can have at most $d$ distinct nonwinning replies, the numbers of secrets
solvable at successive depths are at most $1,d,d^2,\ldots$, provided
the same bound applies to descendants. Place the secrets in this sequence
of slots as early as possible. The resulting sum of depths gives a lower
bound. If this bound cannot improve the best known cost or win the
lexicographic tie-break, search under that guess can stop. A one-step
score may guide the order of evaluation without changing the objective.

In the 216-secret example the five searches in Table~\ref{tab:work}
all return \word{0234} with an additional cost of $902/216$ turns per
secret. A guess evaluation is one attempt to score a candidate guess in
one state. A table read is one access to an already computed pair score.
These counts are tied to the implementations supplied with this article.

\begin{table}[ht]\centering\small
\caption{Work for the four-digit branch \word{0123}, reply $(1,2)$.}
\label{tab:work}
\begin{tabular}{lrr}
\toprule
Search method & Guess evaluations & Pair-score reads\\
\midrule
Direct recursion & 94,765,680 & 268,170,408\\
Memoization & 1,103,832 & 14,149,800\\
Memoization and lower bounds & 1,053,823 & 13,953,934\\
Memoization and symmetry & 38,177 & 348,861\\
Memoization, symmetry and lower bounds & 34,531 & 336,307\\
\bottomrule
\end{tabular}
\end{table}

The two notions of storage also explain a count that at first looks
surprising. For opening \word{0123}, preparing all possible partitions
through the second turn takes 4,699,333 raw score calls, or 2,354,706
distinct unordered pair scores when cached. Extending the direct count
through the third turn gives 950,285,985 calls. The cached count stays
at 2,354,706. Every third-turn group lies within a group whose internal
pairs have already been scored. Table lookups, partitioning and
decision-tree optimization are still required. The accompanying data give
the analogous counts when both no-leading-zero opening classes are examined.

\section{Four decimal digits}
Table~\ref{tab:four} fixes an opening and varies how subsequent consistent
guesses are chosen. Lexicographic order breaks ties. Entropy is the
Shannon entropy of the response probabilities $|S_{q,r}|/|S|$.
The one-step minimax rule minimizes the largest response group.
The last row uses~\eqref{eq:cost}.

\begin{table}[ht]\centering\small
\caption{Mean guesses over every secret. The opening is fixed by the column.}
\label{tab:four}
\begin{tabular}{lrrr}
\toprule
 & Zero allowed & \multicolumn{2}{c}{Zero forbidden}\\
\cmidrule(lr){3-4}
Rule after the opening & \word{0123} & \word{1023} & \word{1234}\\
\midrule
Smallest candidate &5.5603&5.4702&5.4927\\
Minimum mean survivors &5.3190&5.2496&5.2313\\
Minimum largest group &5.3538&5.2754&5.2804\\
Maximum response entropy &5.3137&5.2478&5.2284\\
Minimum mean turns to finish &5.2952&5.2275&5.2072\\
\bottomrule
\end{tabular}
\end{table}

With a leading zero allowed the exact total is 26,688 over 5,040
secrets. The one-step mean-survivor rule uses 26,808 turns, 120 more.
With a leading zero forbidden the optimal costs with openings \word{1023}
and \word{1234} are 23,712 and 23,620 over the same 4,536 secrets.
An opening without zero saves 92 turns across those games when subsequent
play is optimal. Each of these three mean-optimal policies takes at most
seven turns in the recorded games. For the optimal \word{1234} policy,
the numbers finishing in turns one through seven are
$1,13,109,636,2063,1591,123$.

\subsection*{What can a guess known to be wrong buy?}
Tanaka's unrestricted four-digit average with a leading zero allowed is
$26{,}274/5{,}040\approx5.213095$ \cite{tanaka}. The gap from 26,688
is 414 turns over precisely the same secrets. There is also a direct
example with a leading zero forbidden. Starting with \word{1234},
\word{5367} and \word{8529}, suppose the replies are $(0,1)$, $(0,1)$
and $(3,0)$. The survivors are
\[
 \word{8519},\quad\word{8520},\quad\word{8549},\quad
 \word{8629},\quad\word{8729}.
\]
The impossible secret \word{1546}, used as a probe, gives respectively
$(1,1),(1,0),(2,0),(0,1),(0,0)$. Its reply identifies the secret, which
can then be called on the following turn. This uses exactly ten additional
turns over five games. Requiring every guess here to be consistent costs
eleven.

To measure the effect across the game, start with the no-leading-zero
\word{1234} optimal consistent tree. Inspect each state bottom-up. At
states with $4$ to $30$ survivors, test legal probes outside the state.
Choose the one minimizing the number of unordered secret pairs giving
identical replies, breaking ties by numerical order. For $k$ survivors,
one probe followed by trying the members of its reply group in order costs
$2k+\sum_r \binom{|S_{q,r}|}{2}$ in total. Substitute the probe whenever
this improves on the current subtree cost. During replay, a failed guess
within the selected reply group also filters the remaining candidates.
Sixty-nine substituted states are reached. Testing all 4,536 secrets
gives the histogram $1,13,90,638,2169,1570,55$ for turns one through
seven, totalling 23,499 guesses. Thus the unrestricted optimum in this
variant is \emph{at most} $23{,}499/4{,}536\approx5.180556$. The supplementary certificate specifies each probe
by the publicly observed reply history.

\section{Changing the number of digits}
Let the alphabet have $m$ symbols and let each string use $n$ distinct
symbols, with $1\leq n\leq m$. Allowing a leading zero gives
$m!/(m-n)!$ secrets. Forbidding it gives
$(m-1)(m-1)!/(m-n)!$, when zero belongs to the alphabet.
Equation~\eqref{eq:cost} uses the same rule at every length. One family
of responses also has a simple interpretation. With $n-2$ bulls and two
cows, two positions must be interchanged. There are $\binom n2$ possible
secrets, except that if a leading zero is forbidden and the guess contains
zero, the transposition bringing zero to the front must be removed.

For a leading zero allowed, let $h=\max(0,2n-m)$ and let $k$ be the
number of shared symbols. Then $h\leq k\leq n$. For each $k$ the number
of bulls may be any integer from $0$ through $k$, except for $n-1$ bulls
when $k=n$. To construct the response, fix the specified bulls and move
the other shared symbols off their positions in a cycle. A single cow
can exchange places with a newly introduced symbol if $k<n$.
The number of possible response pairs is consequently
\[
 R=\frac{(n+1)(n+2)-h(h+1)}2-1 .
\]
For $n\geq3$ forbidding a leading zero leaves this count unchanged. If a
witness secret starts with zero, exchange positions one and $j$ in both
strings, where $j>1$ has a nonzero opening symbol. Then exchange the
labels of the opening symbols at those positions in both strings.
The guess is restored, the secret has a legal first symbol and the
response is unchanged. Group sizes can still differ across the rules.

\begin{table}[ht]\centering\small
\caption{Exact average-optimal consistent costs through four digits. Each
fraction is the total guess count divided by the number of secrets.}
\label{tab:small}
\begin{tabular}{crr}
\toprule
Digits & Leading zero allowed & Leading zero forbidden\\
\midrule
1 & $55/10=5.5000$ & $45/9=5.0000$\\
2 & $483/90\approx5.3667$ & $417/81\approx5.1481$\\
3 & $3701/720\approx5.1403$ & $3249/648\approx5.0139$\\
4 & $26688/5040\approx5.2952$ & $23620/4536\approx5.2072$\\
\bottomrule
\end{tabular}
\end{table}

A one-digit game with ten symbols can take longer on average than a
three-digit game with 720 secrets (Table~\ref{tab:small}). A wrong
one-digit guess eliminates exactly one secret. At three digits there are
nine possible first replies. At the opposite extreme, the nine-digit
and ten-digit games have the same number of strings, because nine digits
determine the unused tenth digit. At ten digits every guess has all the
secret's symbols, so the cow count is determined by the bull count.
The first-reply count drops from 18 at length nine to 10 at length ten.

\subsection*{Bounds beyond four digits}
For five digits a single response, $(0,2)$ to \word{01234}, leaves
7,800 candidates. We derive lower and upper bounds for each first-response
group. For a set $T$, let $d(T)$ be the maximum number of its nonempty
nonwinning reply groups over consistent guesses. Every descendant
has branching degree at most $d(T)$, since both its guesses and secrets
belong to $T$. Let $B(t,d)$ denote the sum obtained by placing $t$ secrets
at the earliest possible depths with capacities $1,d,d^2,\ldots$.

Fix a first reply and iterate over symmetry representatives for the second
guess. In each resulting group $T$, try every third guess $u$. Charge
$|T|+\sum_{r\ne(n,0)}B(|T_{u,r}|,d(T))$ and minimize over $u$. For
$|T|\leq12$, use the exact cost instead. Sum the bounds over responses
and minimize over second guesses. At most 50 survivors directly after
the first reply are also solved exactly. For an upper bound, a playable
search tries both the minimum-mean-survivor guess and the maximum-entropy
guess at larger descendant states, retaining the cheaper continuation.
For at most 12 candidates the exact solver tries all consistent guesses.

\begin{table}[ht]\centering\small
\caption{Bounds on the five-digit total for each fixed opening.}
\label{tab:five}
\begin{tabular}{lcrrr}
\toprule
Leading zero & Opening & Secrets & Lower total & Upper total\\
\midrule
Allowed & \word{01234} & 30,240 & 166,010 & 174,318\\
Forbidden & \word{10234} & 27,216 & 148,063 & 154,699\\
Forbidden & \word{12345} & 27,216 & 148,089 & 154,671\\
\bottomrule
\end{tabular}
\end{table}

Over free openings, the five-digit optimal mean lies in
$[166010/30240,174318/30240]$ when a leading zero is allowed, and in
$[148063/27216,154671/27216]$ otherwise. The latter interval takes the
smaller lower bound and the smaller upper bound across the two rows.
Both lower bounds exceed the corresponding four-digit optima.

For six through ten digits, a simpler lower bound uses the exact
first-response sizes and fills the depth capacities with $d=R-1$.
An upper bound comes from a strategy that is replayed on every secret. It calls the
lexicographically smallest survivor following the specified opening.
With a leading zero forbidden, both opening classes are tried whenever
both exist. Table~\ref{tab:large} takes the better measured upper
bound and the smaller lower bound across opening classes.

\begin{table}[ht]\centering\small
\caption{Bounds on the optimal mean for longer decimal games. Endpoints
are rounded outwards to three decimal places.}
\label{tab:large}
\begin{tabular}{crrrrr}
\toprule
&\multicolumn{2}{c}{Number of secrets}& First reply &\multicolumn{2}{c}{Optimal mean interval}\\
\cmidrule(lr){2-3}\cmidrule(lr){5-6}
Digits & Zero allowed & Zero forbidden & types & Zero allowed & Zero forbidden\\
\midrule
6&151,200&136,080&24&$[5.316,6.710]$&$[5.269,6.582]$\\
7&604,800&544,320&25&$[5.726,7.587]$&$[5.699,7.467]$\\
8&1,814,400&1,632,960&23&$[6.176,8.700]$&$[6.114,8.581]$\\
9&3,628,800&3,265,920&18&$[6.798,9.951]$&$[6.777,9.834]$\\
10&3,628,800&3,265,920&10&$[8.318,11.106]$&$[8.250,10.985]$\\
\bottomrule
\end{tabular}
\end{table}

\section{Checks and reproducibility}
For lengths one through three, a separate Python bit-set calculation
reproduces the first-response costs obtained in C++ for each legal
opening class. At length four, the pruned and unpruned searches agree
on every first-response optimal cost. Replaying 5,040 games for
\word{0123} and 4,536 games for each of \word{1023} and \word{1234}
checks that all guesses are consistent, identical histories lead to
identical decisions, and each game ends with its correct guess.
A second implementation reproduces all 20 no-leading-zero nonterminal
first-response costs whose groups contain at most 500 candidates. An
independent replay of the probe certificate checks the relaxed rule
and its 23,499 total.

The accompanying archive contains the source, the recorded paths, and
checks for the results above. Search-cost counts depend on the
implementation. The five-digit intervals leave open the exact optimum
and the preferred opening class when a leading zero is forbidden.

\paragraph{Use of generative AI.}
Mingon Kim proposed the solver, the comparison of one-turn and full-game
choices, and the question about reducing computational work. OpenAI
ChatGPT and Codex were used to develop and run the search and verification
programs, check calculations and prepare the Korean and English texts.
The numerical claims are supported by the supplied deterministic programs
and game records.


\begin{thebibliography}{9}
\bibitem{knuth}
D. E. Knuth, The Computer as Master Mind, \emph{Journal of Recreational
Mathematics} \textbf{9}(1) (1976--77), 1--6.
\bibitem{kooi}
B. Kooi, Yet another Mastermind strategy, \emph{ICGA Journal}
\textbf{28}(1) (2005), 13--20.
\href{https://doi.org/10.3233/ICG-2005-28105}{doi:10.3233/ICG-2005-28105}.
\bibitem{tanaka}
T. Tanaka, An optimal MOO strategy, \emph{Proceedings of the Third Game
Programming Workshop} (1996), 202--209. English version,
\href{https://arxiv.org/abs/2207.04845}{arXiv:2207.04845} (2022).
\bibitem{chen}
S.-T. Chen, S.-S. Lin, L.-T. Huang and S.-H. Hsu,
Strategy optimization for deductive games, \emph{European Journal of
Operational Research} \textbf{183}(2) (2007), 757--766.
\href{https://doi.org/10.1016/j.ejor.2006.08.058}{doi:10.1016/j.ejor.2006.08.058}.
\bibitem{jaeger}
G. J\"ager and M. Peczarski, The worst case number of questions in
Generalized AB game with and without white-peg answers,
\emph{Discrete Applied Mathematics} \textbf{184} (2015), 20--31.
\href{https://doi.org/10.1016/j.dam.2014.10.032}{doi:10.1016/j.dam.2014.10.032}.
\bibitem{liu}
C.-L. Liu and Y.-S. Chen, Toward the optimum performance in the
Bulls-and-Cows games, \emph{2012 Conference on Technologies and Applications
of Artificial Intelligence} (2012), 294--299.
\href{https://doi.org/10.1109/TAAI.2012.57}{doi:10.1109/TAAI.2012.57}.
\end{thebibliography}
\end{document}